\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.84in,bottom=.84in]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs}
\graphicspath{{figures/}}
\usepackage[font=small,tableposition=top]{caption}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Cloud Qubits Hear Their Refrigerator},
  pdfauthor={Charles C. Norton},
  pdfsubject={Error-correcting codes and sensor arrays on qubits that answer a common signal with both signs},
  pdfkeywords={quantum error correction, correlated errors, majorization, Poisson binomial distribution, Steinitz lemma, NP-completeness, quantum metrology, superconducting qubits}
}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{1.4ex \@plus .4ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newcommand{\us}{\,\textmu s}
\newcommand{\king}{\texttt{ibm\_kingston}}
\newcommand{\fez}{\texttt{ibm\_fez}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb{R}}
\title{Cloud Qubits Hear Their Refrigerator}
\author{Charles C. Norton}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Machines near a quantum processor shake it, and the error rates of its qubits follow. On two IBM processors a common signal moves the error rates of most qubits. Those of about half of the clearest responders go up when those of the other half go down. We study error-correcting codes in this model, in which qubit $i$ fails with probability $p+g_ix$ for a common signal $x$. Take a decoder that fails exactly when more than $t$ of the $n$ qubits of a block are in error, and let no error rate exceed $t/(n-1)$. If the responses $g_i$ of the block add up to zero, shaking never raises the failure rate, and harder shaking is never worse. If all qubits answer alike and the signal raises their error rates at some moments, the failure rate relative to a quiet chip grows exponentially with $n$ for fixed $t/n$. If $k$ signals move no error rate by more than $p$ and the responses of a chip add up to zero, it can be cut in polynomial time into blocks that fail at most $e^{2k(t+1)/n}$ times as often as on a quiet chip. To decide whether perfectly balanced blocks exist is strongly NP-complete. For any code and any decoder that is not told $x$, we give the mean failure rate over all placements of $n/2$ qubits of either sign to all orders, using a Krawtchouk expansion of Roos. To second order it changes by exactly $-1/(n-1)$ times as much as for $n$ equal qubits, a gain where the failure curve of the code is convex. In recordings of both processors, blocks of ten qubits that answer alike fail up to 16\% more often than on a quiet chip, and balanced blocks do not. We also ask whether entangled qubits hear the signal better. If they lose their phases independently at constant rates, no array in a superposition of two opposite bit strings, whatever its size and shape, beats its members listening apart, and no entangled state gains information more than $e$ times as fast as they do. In an experiment with such superpositions of up to 156 qubits, no array beats its members.
\end{abstract}

\section{Introduction}

Quantum error correction relies on errors that strike the qubits of a code block independently. Causes that act on many qubits at once threaten it. Ionizing particles shorten the lifetimes of a whole chip for milliseconds~\cite{mcewen2022,thorbeck2023,li2025}, and shocks from the cooler of the cryostat flip distant qubits together~\cite{kono2024,binney2026}. Here we study a cause that is gentler and never stops. Machines near the cryostat shake the chip, and the error rates of its qubits follow.

We found it on two 156-qubit processors of IBM, which we reached through the public cloud (Sec.~\ref{sec:hear}). One common signal, the motion of the chip, changes the error rates of most qubits many times a second. It does not push them in the same direction. When the error rates of about half of the clearest responders go up, those of the other half go down.

What does such a signal do to an error-correcting code? The errors of distant qubits rise and fall together, which suggests harm. The answer depends on the signs. Let qubit $i$ of a block of $n$ qubits fail with probability $p+g_ix$ at a moment at which the signal has the value $x$. We call a decoder that fails exactly when more than $t$ qubits are in error a \emph{threshold decoder}. For threshold decoders and error rates of at most $t/(n-1)$ we prove the following.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item If the responses $g_i$ of the block add up to zero, shaking does not raise the failure rate, and harder shaking is never worse than gentler shaking (Theorem~\ref{thm:order}, Corollary~\ref{cor:shaken}).
\item If all qubits of a block answer alike and the signal raises their error rates at some moments, the failure rate relative to a quiet chip grows exponentially with $n$ for fixed $t/n$. For signs at random its logarithm grows at most like $\sqrt n$, with a probability as close to one as desired (Theorem~\ref{thm:growth}).
\item If $k$ signals move no error rate by more than $p$ and the responses of a chip add up to zero, the chip can be cut into blocks that fail at most $e^{2k(t+1)/n}$ times as often as on a quiet chip. The blocks are found in polynomial time (Theorem~\ref{thm:blocks}).
\end{itemize}
To decide whether a chip can be cut into perfectly balanced blocks of four is strongly NP-complete (Theorem~\ref{thm:hard}).

For other decoders the number of errors alone does not decide. For every code and every decoder that is not told $x$, we average over all ways to place $n/2$ qubits of either sign. To second order in the strength of the signal, the mean failure rate changes by exactly $-1/(n-1)$ times as much as for $n$ equal qubits. This is a gain where the failure curve of the code is convex, as it is at small error rates for every code that corrects single errors. The full series follows from an expansion of Roos~\cite{roos2001} (Theorem~\ref{thm:any}). In recordings of both processors, blocks of ten qubits that answer alike fail up to 16\% more often than on a quiet chip, and balanced blocks do not (Sec.~\ref{sec:test}).

If qubits hear machines, entangled qubits might hear them better. For qubits that lose their phases independently at constant rates we show that no array in a superposition of two opposite bit strings, whatever its size and shape, beats its members listening apart (Theorem~\ref{thm:linked}). Partially entangled states can~\cite{huelga1997}, but no entangled state gains information more than $e$ times as fast as the members apart (Theorem~\ref{thm:entangled}). In an experiment with superpositions of two strings of up to 156 qubits, no array beats its members (Sec.~\ref{sec:linked}).

\paragraph{Formal proofs.} Theorem~\ref{thm:order}, the first two claims of Corollary~\ref{cor:shaken}, Eq.~(\ref{eq:ratio}), Theorem~\ref{thm:blocks} without the running time, the reduction in the proof of Theorem~\ref{thm:hard}, Theorem~\ref{thm:linked} and the last step in the proof of Theorem~\ref{thm:entangled} are proved formally in the proof assistant Rocq~\cite{rocq}. There the failure rate is defined as the sum over all error patterns. The files are in the project repository.

\paragraph{Related work.} Let $\lambda$ be the mean number of errors. Hoeffding showed that at $\lambda\le t$ a block with unequal rates has more than $t$ errors at most as often as a block of equal qubits with the same mean rate~\cite{hoeffding1956}. Gleser extended this to the order of Theorem~\ref{thm:order} for $t\ge\lfloor\lambda+2\rfloor$~\cite{gleser1975}, and Boland and Proschan for rates of at most $t/(n-1)$~\cite{boland1983}. Roos expanded the distribution of the number of errors around a binomial distribution in Krawtchouk polynomials~\cite{roos2001}, as did Takeuchi and Takemura for dependent errors~\cite{takeuchi1987}. Theorem~\ref{thm:any} is a consequence of the expansion of Roos. Codes on qubits with fixed unequal error rates have been studied by simulation~\cite{carroll2024} and as disordered systems~\cite{sriram2025}. Error rates that vary in time have been studied for each qubit on its own~\cite{martinez2021}, and correlated noise by its strength and range~\cite{preskill2013,clader2021}. In this work the signal is common to all qubits, and they answer it with both signs.

\section{What the qubits hear}\label{sec:hear}

\begin{figure}[t]
  \centering
\includegraphics[width=.89\linewidth]{hum.pdf}
\caption{A recording of \king{} of 38~s. (a)~Share of excited qubits that survive 50\us{} against the phase of the hum at 29.69~Hz, for two qubits of opposite sign. (b)~Responses of all qubits to the hum. Areas show the swing, colors its sign. (c)~Power spectrum of the decays, with every qubit weighted by its response.}\label{fig:hum}
\end{figure}

The processors \king{} and \fez{} have 156 fixed-frequency transmon qubits each, in a heavy-hexagonal lattice. We excite all qubits but a changing control group, leave them alone for 50\us, and record which of them have decayed, about 14,000 times a second. The time series of the decays contain sharp lines (Fig.~\ref{fig:hum}). On both processors a comb of lines at multiples of 1.40~Hz is the beat of the pulse-tube cooler. The strongest tone of \king{} is a hum at 29.69~Hz, to which 74 of 140 qubits respond clearly. A line at 120~Hz wanders like the power grid, on both processors in the same way. Appendix~\ref{sec:measure} describes the measurements.

Two facts matter here. First, there is one signal. The 20 clearest responders of each processor keep their signs from the strongest tone to three lines of the comb, in 58 of 60 cases on \king{} and in 56 of 60 on \fez. Machines and frequencies differ, but the qubits follow a single displacement $x(t)$ of the chip. Second, the qubits answer it with both signs. In several recordings of \king{} together, 135 and 142 of the clearest responses fall within $45^\circ$ of one phase and of the opposite phase, on \fez{} 113 and 124, and only four fall in between. The error rate of qubit $i$ is therefore
\begin{equation}\label{eq:model}
p_i(x)=p_i+g_i\,x
\end{equation}
with a slope $g_i$ of either sign. Microscopic defects that absorb the energy of a qubit when they are in resonance with it~\cite{muller2019} explain the slopes. The motion shifts a defect, as strain is known to do~\cite{grabovskij2012}, and the qubit decays faster or slower depending on the side on which the defect lies.

The swings are large. The lifetimes of the best responders change by up to a factor of two within one cycle of the hum, which lasts 34~ms. This is slow compared with a round of error correction, which takes about a microsecond. Within a round $x$ is constant, and we assume that the errors are independent given $x$. The slopes last for minutes and are redrawn within half an hour.

\section{One signal}\label{sec:one}

Let $p=(p_1,\dots,p_n)$ with $0\le p_i<1$ be the error rates of the $n$ qubits of a block at one moment. Let $S$ be the number of qubits in error and
\[
T_t(p)=\Pr(S>t)
\]
the probability of more than $t$ errors, with which a threshold decoder fails. For a number $p$ we write $Q_t(p)=T_t(p,\dots,p)$ for the failure rate of a quiet block of equal qubits. The odds of an error add up to
\[
O(p)=\sum_{i=1}^n\frac{p_i}{1-p_i},
\]
which at small rates is close to the mean number of errors. For $1\le t\le n-1$ we call the rates $p$ \emph{moderate} if $O(p)\le t$ or if no rate exceeds $t/(n-1)$.

\begin{lemma}\label{lem:mode}
$(k+1)\Pr(S=k+1)\le O(p)\Pr(S=k)$ for $0\le k<n$. If no odds $p_i/(1-p_i)$ exceed $\omega$, then also $(k+1)\Pr(S=k+1)\le(n-k)\,\omega\Pr(S=k)$.
\end{lemma}
\begin{proof}
With the odds $o_i=p_i/(1-p_i)$ we have $\Pr(S=k)=e_k(o)\prod_i(1-p_i)$, where $e_k$ is the elementary symmetric polynomial of degree $k$. Let $e_k^{(i)}$ be this polynomial in the variables other than $o_i$. In $(k+1)\,e_{k+1}(o)=\sum_i o_i\,e_k^{(i)}$ every summand is at most $o_i\,e_k(o)$. If all $o_i\le\omega$, the sum is at most $\omega\sum_ie_k^{(i)}=\omega\,(n-k)\,e_k(o)$, because every product of $k$ variables lacks $n-k$ of them.
\end{proof}

\begin{lemma}\label{lem:pair}
Let $q$ arise from $p$ by moving two rates apart with their sum fixed, so that $q_i+q_j=p_i+p_j$ and $q_iq_j\le p_ip_j$. If $q$ is moderate, then $T_t(q)\le T_t(p)$.
\end{lemma}
\begin{proof}
Let $S'$ be the number of errors among the other $n-2$ qubits. At least one of the qubits $i$ and $j$ is in error with probability $p_i+p_j-p_ip_j$, and both are with probability $p_ip_j$. Hence
\[
T_t(p)=\Pr(S'>t)+(p_i+p_j)\Pr(S'=t)+p_ip_j\bigl[\Pr(S'=t-1)-\Pr(S'=t)\bigr].
\]
If the bracket is not negative, $T_t$ does not rise when the product of the two rates gets smaller while their sum stays the same. If $O(q)\le t$, the odds of the other qubits add up to at most $t$, and $\Pr(S'=t)\le\Pr(S'=t-1)$ by Lemma~\ref{lem:mode}. If no rate exceeds $t/(n-1)$ and $t<n-1$, no odds exceed $t/(n-1-t)$, and the second part of Lemma~\ref{lem:mode}, for $n-2$ qubits and $k=t-1$, gives $t\Pr(S'=t)\le t\Pr(S'=t-1)$. For $t=n-1$ we have $\Pr(S'=t)=0$.
\end{proof}

A vector $q$ \emph{majorizes} $p$, written $p\prec q$, if $p$ is a weighted average of permutations of $q$. Equivalently, $p$ arises from $q$ in finitely many steps, each of which brings two entries closer together and keeps their sum~\cite{marshall2011}.

\begin{theorem}[Unequal rates]\label{thm:order}
Let $1\le t\le n-1$, let $p\prec q$ and let $q$ be moderate. Then $T_t(q)\le T_t(p)$.
\end{theorem}
\begin{proof}
Follow the steps from $q$ to $p$. Since $u/(1-u)$ is convex, no step raises $O$, and no step raises the largest rate. The rates stay moderate all along. Read backwards, each step moves two rates apart and does not raise $T_t$, by Lemma~\ref{lem:pair}.
\end{proof}

For rates of at most $t/(n-1)$ this is the theorem of Boland and Proschan~\cite{boland1983}. The condition on the odds admits single rates above this limit, as on a chip with a few bad qubits.

\begin{corollary}[A balanced block]\label{cor:shaken}
Let $1\le t\le n-1$, let the rates be $p_i(x)=p+g_ix$ with $\sum_ig_i=0$, and let them lie in $[0,1)$ and be moderate for all values of $x$. Then the block fails at no moment more often than a quiet one, $T_t(p(x))\le Q_t(p)$. Moreover $T_t(p(x'))\le T_t(p(x))$ if $x$ lies between $0$ and $x'$. If $x$ is random, the mean failure rate is at most $Q_t(p)$. The block fails less often than a quiet one if its rates are positive and not all equal and if $O<t$ or all rates are below $t/(n-1)$.
\end{corollary}
\begin{proof}
The vector $(p,\dots,p)$ is the average of all permutations of $p(x')$. For $x=\lambda x'$ with $0\le\lambda\le1$, $p(x)=(1-\lambda)(p,\dots,p)+\lambda\,p(x')$ is then a weighted average of permutations of $p(x')$ as well, so that $p(x)\prec p(x')$. Under the conditions of the last sentence the bracket in the proof of Lemma~\ref{lem:pair} is positive in every step, and at least one step changes the product.
\end{proof}

If the rates differ already at rest, the same argument shows that a balanced block with moderate rates never fails more often than a quiet block of $n$ equal qubits with the same mean rate. For this comparison alone it is enough that the mean number of errors is at most $t$. Where it is $t+1$ or more, unequal rates never lower $T_t$~\cite{hoeffding1956}.

Theorem~\ref{thm:order} treats threshold decoders, for which only the number of errors counts. The next result holds for every code and every decoder that is not told $x$. Let $f(e)$ be the probability that the decoder fails when the qubits in the set $e$ are in error, and let $f_w$ be the mean of $f(e)$ over all sets of $w$ qubits. At equal rates $p$ the code fails with the probability
\[
P(p)=\sum_{w=0}^nf_w\,b_w(p),\qquad b_w(p)=\binom nw\,p^w(1-p)^{n-w}.
\]
We call $P$ the failure curve of the code. For unequal rates $p_1,\dots,p_n$ and any number $p$ let $a_j$ be the elementary symmetric polynomial of degree $j$ in the differences $p_1-p,\dots,p_n-p$. Roos proved the Krawtchouk expansion~\cite[Theorem~1 and Eq.~(6)]{roos2001}
\[
\Pr(S=w)=\sum_{j=0}^n\frac{(n-j)!}{n!}\,a_j\,b_w^{(j)}(p),
\]
which one can also read off from $\prod_i\bigl(1+p_i(z-1)\bigr)=\sum_ja_j\,(z-1)^j\,\bigl(1+p(z-1)\bigr)^{n-j}$. It concerns the number of errors. Random placement carries it over to the failure rate of any code.

\begin{theorem}[Any code, any decoder]\label{thm:any}
Assign the rates $p_1,\dots,p_n$ to the qubits in random order, with all orders equally likely. The mean failure rate is, for any $p$,
\[
\sum_{j=0}^n\frac{(n-j)!}{n!}\,a_j\,P^{(j)}(p).
\]
If $n$ is even and the rates are $p+a$ for one half of the qubits and $p-a$ for the other half, it is
\[
\overline F(a)=\sum_{m=0}^{n/2}(-1)^m\,\frac{\binom{n/2}{m}}{\binom{n}{2m}}\,\frac{a^{2m}}{(2m)!}\,P^{(2m)}(p)
=P(p)-\frac{a^2}{2(n-1)}\,P''(p)+O(a^4).
\]
\end{theorem}
\begin{proof}
In random order, given $S=w$, all sets of $w$ qubits are equally likely to be the ones in error. The mean failure rate is therefore $\sum_wf_w\Pr(S=w)$, and the expansion of Roos gives the first claim. For the rates $p\pm a$ we have $\sum_ja_jz^j=(1-a^2z^2)^{n/2}$. Hence $a_{2m}=(-1)^m\binom{n/2}{m}a^{2m}$, and the other $a_j$ vanish.
\end{proof}

If all qubits spend half of the time at $p+a$ and half at $p-a$ together, the mean failure rate is $P(p)+\frac12a^2P''(p)+O(a^4)$. To second order, qubits of both signs in random places change it by exactly $-1/(n-1)$ times as much. Where $P''(p)>0$ this is a gain, and some placement makes a gently shaking chip better than the quiet one. At small rates this is so for every code that corrects single errors. Where $P''(p)<0$ it is a loss on average. For threshold decoders no average is needed, because they count errors only. If a decoder corrects all sets of up to $t$ errors and $f_w$ does not fall with $w$, Theorem~\ref{thm:order} and Corollary~\ref{cor:shaken} hold for the mean over all placements, because this mean is a combination of $T_t,T_{t+1},\dots$ with nonnegative weights.

How much is at stake? We compare blocks of growing length with threshold decoders and $t=\lfloor\theta n\rfloor$ for a fixed $0<\theta<1$. Two more facts are needed. For equal rates $q\ge p$,
\begin{equation}\label{eq:ratio}
Q_t(q)\le\Bigl(\frac qp\Bigr)^{t+1}Q_t(p),
\end{equation}
because $Q_t(q)$ is $(n-t)\binom nt\int_0^qu^t(1-u)^{n-t-1}\,du$, and the substitution $u=qv/p$ turns the integral into one over $[0,p]$ with the factor $(q/p)^{t+1}$ and an integrand that is not larger. And $\frac1n\log Q_t(q)\to-D(\theta\|q)$ for $q<\theta$, with $D(\theta\|q)=\theta\log\frac\theta q+(1-\theta)\log\frac{1-\theta}{1-q}$.

\begin{theorem}[Growth of the loss]\label{thm:growth}
Let the rates be $p(1+ms_ix)$ with $p>0$, $0<m\le1$, signs $s_i=\pm1$ and a random signal $x\in[-1,1]$ whose distribution does not depend on $n$. Let $p(1+m)<\theta$, and let $L_n$ be the mean failure rate divided by $Q_t(p)$.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item[(a)] Let all signs be equal to $s$, and let $u$ be the smallest number that $sx$ exceeds with probability zero. If $u>0$, then $\frac1n\log L_n\to D(\theta\|p)-D(\theta\|p(1+mu))>0$. If $u\le0$, then $L_n\le1$.
\item[(b)] If the signs are independent and fair and $n$ is large enough, $L_n\le\exp\bigl(mc\,(t+1)/\sqrt n\bigr)$ with probability at least $1-2e^{-c^2/2}$ for every $c>0$.
\item[(c)] If the block is balanced and $n$ is large enough, $L_n\le1$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The failure rate $Q_t(p(1+msx))$ grows with $sx$. For $u\le0$ it is at most $Q_t(p)$. For $u>0$ it is at most $Q_t(p(1+mu))$, and for every $0<\varepsilon<u$ it exceeds $Q_t(p(1+m(u-\varepsilon)))$ with positive probability. Take logarithms, divide by $n$, and let first $n\to\infty$ and then $\varepsilon\to0$. The limit is positive, since $D(\theta\|q)$ falls with $q$ for $q<\theta$. (b) and (c) For large $n$ no rate exceeds $t/(n-1)$, since $p(1+m)<\theta$. Let $h=\sum_is_i$. By Theorem~\ref{thm:order} the block fails at most as often as equal qubits with the mean rate $p(1+mhx/n)$, and by Eq.~(\ref{eq:ratio}) at most $(1+m|h|/n)^{t+1}\le\exp(m|h|(t+1)/n)$ times as often as a quiet block. For independent signs $|h|<c\sqrt n$ with probability at least $1-2e^{-c^2/2}$~\cite{hoeffding1963}.
\end{proof}

What counts in (a) is whether the signal ever raises the common error rate. A signal that only lowers it does no harm.

\begin{figure}[t]
  \centering
\includegraphics[width=\linewidth]{codes.pdf}
\caption{Failures of code blocks on a shaking chip, divided by those on a quiet chip. (a)~Exact values for $p=0.02$, $t=(n-1)/2$ and a sinusoidal signal that changes each error rate by a factor of two within a cycle. For signs at random the median and the middle 80\% of 200 blocks are shown. (b)~Blocks of ten qubits in four recordings of two processors, for more than four and more than five errors. Black marks: expected from the strongest tone alone.}\label{fig:codes}
\end{figure}

Figure~\ref{fig:codes}a shows exact values for a repetition code. If the error rates swing by a factor of two, as the strongest responses on \king{} do, a block of 21 qubits that answer alike fails 5.5 times as often as on a quiet chip, and a block of 81 such qubits 12,900 times as often. Balanced blocks fail 0.87 and 0.62 times as often.

\section{Several signals}\label{sec:many}

Several machines may act on a chip in different ways. Let the signals $x$ take values in a bounded set $K\subset\R^k$ that spans $\R^k$, and let qubit $i$ have the rate $p+\langle g_i,x\rangle$ with $g_i\in\R^k$. We assume that no signal moves a rate by more than $p$, so that $|\langle g_i,x\rangle|\le p$ on $K$. For signals that swing equally far in opposite directions this is no restriction, since a rate is never negative.

\begin{theorem}[Nearly balanced blocks]\label{thm:blocks}
Let $N=Ln$ qubits have rational responses with $\sum_ig_i=0$, and let $1\le t\le n-1$. The qubits can be divided in polynomial time into $L$ blocks of $n$ such that with a threshold decoder every block fails at most
\[
e^{2k(t+1)/n}
\]
times as often as a quiet block of equal qubits, at every $x\in K$ at which its rates are moderate. If $p<1/2$ and $p\le t/(2(n-1))$, this is every $x\in K$.
\end{theorem}
\begin{proof}
$\|u\|=\sup_{x\in K}|\langle u,x\rangle|$ is a norm on $\R^k$, and $\|g_i\|\le p$. By the Steinitz lemma, with the constant of Grinberg and Sevast'yanov~\cite{grinberg1980,barany2008}, the qubits can be ordered such that all partial sums of their responses have a norm of at most $kp$. The proof is an algorithm. Let $V_N$ be the set of all qubits with the weights $\lambda_i=(N-k)/N$. Given a set $V_j$ of $j>k$ qubits and weights $0\le\lambda_i\le1$ with $\sum\lambda_ig_i=0$ and $\sum\lambda_i=j-k$, consider all such weights whose sum is $j-k-1$ instead. They form a polytope, which is not empty, since the given weights can be scaled. At an extreme point at most $k+1$ weights lie strictly between $0$ and $1$. If none were $0$, at least $j-k-1$ would be $1$ and the sum would be too large. So one weight is $0$. Remove this qubit to obtain $V_{j-1}$ and its weights. Qubits removed earlier come later in the order. The sum of the responses in $V_j$ is $\sum(1-\lambda_i)g_i$ and has a norm of at most $\bigl(j-(j-k)\bigr)p=kp$, and for $j\le k$ the bound is trivial. Each extreme point is found by a linear program.

Cut the order into consecutive blocks. The sum $h$ of the responses in a block is a difference of two partial sums, so that $\|h\|\le2kp$. For $x\in K$ the mean rate of the block is at most $p(1+2k/n)$. If its rates are moderate, it fails at most as often as equal qubits with the same mean rate by Theorem~\ref{thm:order}, and at most $(1+2k/n)^{t+1}$ times as often as with $p$ by Eq.~(\ref{eq:ratio}). No rate exceeds $2p$, so that all rates are moderate if $p\le t/(2(n-1))$.
\end{proof}

The bound contains neither the strength of the signals nor the length of the blocks, apart from the ratio $t/n$. For one signal and the repetition code it is close to $e$. The order of the qubits depends only on their responses, not on $t$, $n$ or $K$. In practice the blocks are better than the bound. On random chips of 120 qubits with up to five signals of the largest possible strength, the algorithm gives blocks of 15 qubits that fail at most 1.7 times as often as on a quiet chip. If the responses do not add up to zero, the same order of their differences from the mean leaves only the mean itself, which shakes every division of the chip alike.

Perfect balance is harder to get.

\begin{theorem}[Perfect balance]\label{thm:hard}
Given integers $g_1,\dots,g_{4L}$, it is strongly NP-complete to decide whether the qubits can be divided into $L$ blocks of four whose responses each add up to zero.
\end{theorem}
\begin{proof}
A division is checked in polynomial time. We reduce from \textsc{3-Partition}, which is strongly NP-complete~\cite{garey1975}: given positive integers $a_1,\dots,a_{3L}$ with $B/4<a_i<B/2$ and $\sum_ia_i=LB$, can they be divided into $L$ triples with the sum $B$? Take the responses $a_1,\dots,a_{3L}$ and $L$ times $-B$. A block with $j$ entries $-B$ is balanced if its other $4-j$ entries add up to $jB$. For $j=0$ their sum is positive, for $j=2$ it is less than $B$, for $j=3$ less than $B/2$, and for $j=4$ it is $0$. Only $j=1$ is possible, so that balanced blocks are triples with the sum $B$ and one entry $-B$ each.
\end{proof}

The problem also contains \textsc{4-Partition}~\cite{garey1979}. Subtracting their mean from its numbers turns quadruples with the right sum into balanced blocks.

\section{Blocks on two processors}\label{sec:test}

We test the corollary on four recordings of 26 to 38~s, two of each processor. The first half of a recording shows how every qubit answers the strongest tone. From qubits that are excited in the same shots we form blocks of ten. Blocks that answer alike contain the ten strongest responders of one sign. Balanced blocks contain five strong responders of either sign. Blocks that hardly answer contain the weakest responders. A decay counts as an error. In the second half of the recording we count the shots in which more than $t$ qubits of a block decay, and divide by the number for independent qubits with the same constant rates. The qubits were left alone for 50\us, much longer than a round of error correction, which makes failures frequent enough to count. For $t=5$ the condition of Theorem~\ref{thm:order} holds throughout a cycle of the strongest tone in 31 of the 32 balanced blocks.

\begin{table}[t]
  \centering
\caption{Failures of blocks of ten qubits, divided by those expected on a quiet chip, with standard errors in the last digits.}\label{tab:blocks}
\footnotesize
\begin{tabular}{@{}lcccccc@{}}
\toprule
& \multicolumn{2}{c}{Answer alike} & \multicolumn{2}{c}{Balanced} & \multicolumn{2}{c}{Hardly answer}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(l){6-7}
Recording & $t=4$ & $t=5$ & $t=4$ & $t=5$ & $t=4$ & $t=5$\\
\midrule
\king, 20:55 & $1.072(5)$ & $1.161(10)$ & $1.001(5)$ & $1.005(9)$ & $1.006(10)$ & $1.010(25)$\\
\king, 23:59 & $1.067(6)$ & $1.113(12)$ & $1.000(6)$ & $0.999(11)$ & $1.023(10)$ & $1.087(25)$\\
\fez, 21:20 & $1.012(3)$ & $1.043(5)$ & $0.999(3)$ & $0.990(5)$ & $1.004(4)$ & $1.012(7)$\\
\fez, 00:00 & $1.009(3)$ & $1.033(4)$ & $0.998(3)$ & $0.996(4)$ & $1.002(3)$ & $1.007(6)$\\
\midrule
All four & $1.024(2)$ & $1.054(3)$ & $0.999(2)$ & $0.995(3)$ & $1.004(2)$ & $1.011(4)$\\
\bottomrule
\end{tabular}
\end{table}

Figure~\ref{fig:codes}b and Table~\ref{tab:blocks} show the result. Blocks that answer alike fail more often than on a quiet chip in all four recordings, by up to 16\%. In balanced blocks the excess is gone. Taken together they fail $0.995\pm0.003$ times as often as on a quiet chip for $t=5$. The gain predicted for the present swings is small, 0.3\% from the strongest tone, and is not resolved. In three of the four recordings the excess of the blocks that answer alike is larger than the strongest tone explains. Other lines of the spectrum contribute with the same signs.

\section{Do linked qubits hear better?}\label{sec:linked}

A chip that follows its surroundings is also a sensor. Qubits hear the signal by their phase as well as by their lifetime. In a Ramsey experiment on \king{} the frequencies of the clearest qubits swing by up to 1.1~kHz with the hum, again with both signs. Entangled qubits can collect phase together. We call an array $A$ of qubits \emph{linked} if it starts in the state $(|s\rangle+|\bar s\rangle)/\sqrt2$, where $\bar s$ is the opposite of the bit string $s$. The string is chosen such that all responses add up. While the array listens for the time $\tau$, its phase grows by $G\tau x$ with $G=\sum_{i\in A}|g_i|$. If the qubits lose their phases independently at the constant rates $\lambda_i>0$, the contrast of the array falls as $e^{-\Lambda\tau}$ with $\Lambda=\sum_{i\in A}\lambda_i$. Read in the best direction, one shot then yields the Fisher information $G^2\tau^2e^{-2\Lambda\tau}$ about a small $x$. With a dead time $d\ge0$ per shot, the array gains information at the rate
\[
R_A(\tau)=\frac{G^2\tau^2}{\tau+d}\,e^{-2\Lambda\tau}.
\]
The gates that link the array are taken to be perfect and instantaneous.

\begin{theorem}[Linked arrays]\label{thm:linked}
Let the qubits lose their phases independently at constant rates $\lambda_i>0$. For every linked array $A$, every time $\tau>0$ and every dead time $d\ge0$, the members of $A$ gain information at least as fast if qubit $i$ listens alone for the time $\tau_i=\Lambda\tau/\lambda_i$,
\[
R_A(\tau)\le\sum_{i\in A}R_{\{i\}}(\tau_i).
\]
\end{theorem}
\begin{proof}
All exponents agree, since $\lambda_i\tau_i=\Lambda\tau$. Because $\lambda_i\le\Lambda$,
\[
\sum_i\frac{g_i^2\tau_i^2}{\tau_i+d}=\Lambda\tau^2\sum_i\frac{g_i^2}{\lambda_i}\,\frac{\Lambda}{\Lambda\tau+\lambda_id}\ge\frac{\tau^2}{\tau+d}\,\Lambda\sum_i\frac{g_i^2}{\lambda_i}\ge\frac{\tau^2}{\tau+d}\Bigl(\sum_i|g_i|\Bigr)^2,
\]
where the last step is the Cauchy--Schwarz inequality with $\Lambda=\sum_i\lambda_i$.
\end{proof}

For equal qubits without dead time this is a result of Huelga et al.~\cite{huelga1997}: maximally entangled states are no better than single qubits. The theorem extends it to unequal qubits, dead times and arrays of any shape. The shape enters only through the members it includes. Other entangled states can do better. For equal qubits Huelga et al.\ found gains with partially entangled states. The next theorem limits them.

\begin{theorem}[Any entangled state]\label{thm:entangled}
Let the qubits of an array $A$ lose their phases independently at constant rates $\lambda_i>0$. Let the array start in any state, which may involve further qubits that do not listen, and let it be read by any measurement. If it listens for the time $\tau>0$ per shot, with a dead time $d\ge0$, it gains information about $x$ at a rate of at most
\[
e\,\sum_{i\in A}R_{\{i\}}\Bigl(\tau+\frac1{2\lambda_i}\Bigr).
\]
\end{theorem}
\begin{proof}
The signal and the noise act on each qubit by rotations about the same axis and commute, so that the information does not depend on $x$, and we may take $x=0$. There the quantum Fisher information depends only on the state and its first derivative. Let $\eta_i=e^{-\lambda_i\tau}=\cos\alpha_i$ be the contrast of qubit $i$ and $\varphi_i=g_i\tau x$ its phase, and let $c_i=\eta_i/\sqrt{1-\eta_i^2}$. Rotate the phase of qubit $i$ by $\alpha_i$ with probability $\frac12(1+c_i\varphi_i)$ and by $-\alpha_i$ otherwise. This multiplies its coherence by
\[
\tfrac12(1+c_i\varphi_i)\,e^{i\alpha_i}+\tfrac12(1-c_i\varphi_i)\,e^{-i\alpha_i}=\cos\alpha_i+i\,c_i\varphi_i\sin\alpha_i=\eta_i(1+i\varphi_i),
\]
which to first order is what signal and noise do. To this order the state of the array arises from independent coins in a way that does not depend on $x$. It holds no more information than the coins,
\[
\sum_ic_i^2g_i^2\tau^2=\sum_i\frac{g_i^2\tau^2}{e^{2\lambda_i\tau}-1}.
\]
Let $v=2\lambda_i\tau$ and $\delta=2\lambda_id$. The rate $e\,R_{\{i\}}(\tau+1/(2\lambda_i))$ divided by the share of qubit $i$ in this sum per unit of time is
\[
\frac{(v+1)^2}{v^2}\,\frac{v+\delta}{v+1+\delta}\,(1-e^{-v})\ge\frac{v+1}v\,(1-e^{-v})\ge1,
\]
since $e^v\ge1+v$.
\end{proof}

In terms of the uncertainty the limit is a factor of $\sqrt e$. For equal qubits without dead time it was derived by Escher et al.~\cite{escher2011}, and spin squeezing approaches it in large arrays~\cite{ulam2001}. If the phases are lost more slowly at first, linked arrays can win by more~\cite{chin2012}.

\begin{figure}[t]
  \centering
\includegraphics[width=\linewidth]{linked.pdf}
\caption{Linked qubits listening to the hum at 29.69~Hz on \king. The strength is the squared signal-to-noise ratio. (a)~All 156 qubits, linked in compact groups, for three durations of the circuit from the first to the last gate. (b)~Single arrays of different shapes and their members apart, both for 6\us.}\label{fig:linked}
\end{figure}

We tested linked arrays on \king. A first run maps the responses of all qubits listening alone, and the arrays are built from this map at once. In one series all 156 qubits listen in every circuit, linked in compact groups of 1, 2, 4, 8, 16, 32, 78 or 156. Further circuits contain a single array each: a line of 16 qubits, a loop of 12 around a cell of the lattice, a compact disk of 16, a tree of 19 that branches like a fractal, and two arrays of 5 and 16 qubits grown along the clearest responders. The circuits take turns, and those that are compared last equally long.

No linked array hears the hum better than its members apart (Fig.~\ref{fig:linked}). Pairs do as well as single qubits. Larger groups fall behind, for every duration. The state that links all 156 qubits keeps a contrast of about 0.001. The fractal reaches a strength of $2\pm2$, where its members apart reach $98\pm14$. The best arrangement is the simplest, 156 single qubits that listen for 25\us.

\section{Conclusions}

With a threshold decoder and error rates of at most $t/(n-1)$, shaking is harmless, and in theory even useful, if the responses of a block add up to zero. If all its qubits answer alike and the signal raises their error rates at some moments, the damage grows exponentially with the block at fixed $t/n$. What decides is a set of slopes that can be measured in less than a minute. On the two processors studied here they last for minutes, so that blocks would have to be chosen anew now and then.

Two questions are open. Blocks on a real chip should also be connected. We do not know how hard it is to balance them under this condition. Threshold decoders and rates below $t/(n-1)$ are natural for codes whose distance grows in proportion to their length, whereas large surface codes live with more than $t$ errors and are covered by Theorem~\ref{thm:any} alone. Which placement of the signs is best for them is not known. A decoder that is told the signal can do better than all those considered here.

\appendix
\section{Measurements}\label{sec:measure}

\begin{table}[t]
  \centering
\caption{Recordings. In the decay recordings, excited qubits were left alone for 50\us. The last two lines belong to Sec.~\ref{sec:linked}.}\label{tab:recordings}
\footnotesize
\begin{tabular}{@{}llrrl@{}}
\toprule
Processor & Start (UTC), January 2027 & Shots & Duration & Purpose\\
\midrule
\king & 1st, 20:55:14 & 528,000 & 38 s & decays, blocks\\
\king & 1st, 21:01:02 & 86,000 & 10 s & decays with three repetition rates\\
\fez & 1st, 21:20:30 & 368,000 & 26 s & decays, blocks\\
\king & 1st, 21:24:47 & 76,000 & 6 s & decays\\
\king & 1st, 21:50:06 & 3,080,000 & 223 s & decays, both processors at once\\
\fez & 1st, 21:50:50 & 2,960,000 & 207 s & decays, both processors at once\\
\king & 1st, 23:59:49 & 528,000 & 38 s & decays, blocks\\
\fez & 2nd, 00:00:55 & 528,000 & 37 s & decays, blocks\\
\fez & 2nd, 02:01:44 & 5,000,000 & 344 s & decays, both processors at once\\
\king & 2nd, 02:01:53 & 5,000,000 & 357 s & decays, both processors at once\\
\king & 2nd, 17:11:29 & 600,000 & 29 s & map of single qubits\\
\king & 2nd, 17:14:09 & 7,760,000 & 241 s & linked arrays\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Decays.} In every shot the qubits are reset, excited by a $\pi$ pulse, left alone for 50\us{} and measured. A shot takes about 72\us{} on \king{} and 69\us{} on \fez. Eight settings take turns, each of which leaves a different quarter of the qubits in the ground state. Qubits that decay in more than half of the shots or are misread in more than 10\% when not excited are left out. The swing of the misread unexcited qubits is only $5.1\pm0.2$\% of that of the decays, so that the signal acts on the lifetimes and not on the readout.

\paragraph{Tones.} For qubit $i$ let $e_i(t)$ be one for a decay and zero for a survival in shot $t$, minus the mean, and zero if the qubit was not excited. Its response at the frequency $\nu$ is $z_i=\sum_te_i(t)e^{-2\pi i\nu t}$. A qubit responds clearly if $|z_i|$ exceeds five times the r.m.s.\ value of the noise. If all qubits follow one signal with real slopes, $z_i=g_iAe^{i\varphi}$ up to noise. The common phase is $\varphi=\frac12\arg\sum_iz_i^2$, and $g_i$ is proportional to the real part of $z_ie^{-i\varphi}$. Idle times of 0, 40 and 100\us{} added to every shot leave the hum at $29.68\pm0.05$~Hz, so that it is no echo of the repetition rate, and put the spacing of the comb at $1.399\pm0.003$~Hz. The comb stands 17 and 15 standard deviations above combs of other spacing on \king{} and \fez. Pulse-tube coolers beat at 1.4~Hz~\cite{kono2024,binney2026,olivieri2017}.

\paragraph{Machines.} The line at 120~Hz wanders by hundreds of parts per million within a minute, on both processors at the same moments. In 36 windows of 10~s the two timing errors have a correlation of 0.997. A tone of \king{} at 37.24~Hz takes over $1.00\pm0.02$ of this wander and comes from a machine on the mains. The hum takes over $-0.06\pm0.17$. Its frequency stays between 29.691 and 29.698~Hz over five hours, 1.0\% below 30~Hz, which fits a motor with an electronic drive. The wander of the grid also shows that parts of two recordings were returned in exchanged order, as the job records confirm.

\paragraph{Persistence.} The responses of two recordings of \king{} within three minutes have a correlation of 0.84 to 0.95, and of 0.40 at most after 25 minutes and more. On \fez{} the values are 0.77 to 0.88 and 0.15 at most.

\paragraph{Linked arrays.} A tree of two-qubit gates prepares the state $(|s\rangle+|\bar s\rangle)/\sqrt2$ of a group in as few steps as possible. The group listens, the tree is undone, and the phase is read from the root of the tree in four directions that take turns. The gates take between 0.1\us{} for single qubits and 3.5\us{} for all 156. Shots are sorted by the number of other members that do not return to the ground state, and each class counts with the contrast it has. The groups of a circuit are weighted by the response expected from the map. The strength is $|z|^2-1$, where $z$ is the weighted amplitude at the hum in units of its noise, taken from frequencies 0.5 to 1.2~Hz away. The map was recorded three minutes before the arrays.

\paragraph{Code and data availability.} The scripts are included in \texttt{anc/}: \texttt{theorems.py} checks the theorems by exact calculation on random cases, \texttt{blocks.py} makes Table~\ref{tab:blocks}, \texttt{arrays.py} and \texttt{linked.py} build and evaluate the linked arrays, and \texttt{figures.py} and \texttt{figures\_codes.py} draw the figures. The recordings, a full account of the measurements and the formal proofs (\texttt{shaken.v} and \texttt{steinitz.v}, checked with Rocq 9.0) are available in the project repository (\url{https://github.com/CharlesCNorton/chiphum}).

\paragraph{Acknowledgements.} The author thanks the moderators of Hexagon for pointing out the relation of Theorem~\ref{thm:any} to the expansion of Roos.

\end{document}